\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The four-zero threshold for matrix completion and tensor rank with one varying entry}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{question}{Question}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\definecolor{teal}{HTML}{12565B}
\definecolor{copper}{HTML}{86451E}
\definecolor{wash}{HTML}{E9F2F1}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}

\title[The four-zero threshold]{The four-zero threshold for matrix completion and tensor rank with one varying entry}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Four prescribed zeros in a fixed matching, with all other pins equal
to one, suffice to realize every finite commutative rational algebra
as a rank-two completion ring. They also realize every affine
scheme of finite type over the rationals on a finite open cover,
with unique reconstruction from one column. A single chart captures
all formally real points. Three zeros force every isolated geometric
completion into $\Q(\sqrt{-3})$ and cover positive-dimensional
components by rational or elliptic curves. Every elliptic curve over
$\overline{\Q}$ occurs at three zeros, whereas two allow only rational
curve components. We realize all closed smooth manifolds, integral
cyclotomic rings and an elliptic family whose counts recover the
Mordell--Weil rank and regulator. Over each number field,
one variable entry in a binary tensor realizes every computably
enumerable set along arithmetic progressions. The global rank takes
two consecutive values. All local and geometric ranks stay at the
lower value.
\end{abstract}
\maketitle
\tableofcontents

\section{The threshold}
Let $M$ be a finite partial matrix whose prescribed entries belong to $\{0,1\}$, all its
unspecified entries being independent. Let $V_M$ be the affine scheme cut out in the space
of its unprescribed entries by all $3\times3$ minors. Work in characteristic zero. The
genus of a curve means the geometric genus of its smooth projective model. For the field
of definition of an isolated geometric point we retain all coordinates of the completed
matrix.

\begin{maintheorem}\label{zero:main}
The following conclusions hold in every matrix size.
\begin{enumerate}[label=(\roman*)]
\item With at most three prescribed zeros every isolated geometric point of $V_M$ has all entries in $\Q(\sqrt{-3})$. In particular every isolated real point that is also geometrically isolated is rational. The quadratic field occurs on a $4\times4$ matrix with three zeros.
\item With at most three prescribed zeros every positive-dimensional irreducible component of $V_M$ over $\mathbb C$ is covered at general points by rational or elliptic curves. No such component has a smooth projective model of general type. If at most two entries are prescribed zero, every curve component has genus zero.
\item Every elliptic curve over $\overline{\Q}$ occurs birationally as a geometric irreducible component of a rank-two completion scheme with three zeros. All remaining prescribed entries are one. An explicit example has nine rows and eleven columns.
\item Four prescribed zeros are necessary and sufficient for universal realization of finite-dimensional commutative rational algebras as entire completion rings. Four also suffice to realize every integral affine $\Q$-variety birationally, with all the zeros in one fixed matching.
\end{enumerate}
\end{maintheorem}
Unit entries encode incidences \cite{LV}. A zero constrains the
affine chart. We study its motion and then the configurations with
a positive-dimensional stabilizer.

\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
Number of zeros & Isolated coordinates & Curve components\\\midrule
At most two & Rational & Genus zero\\
Three & In $\Q(\sqrt{-3})$ & Genus at most one; all elliptic types occur\\
Four suffice & Every finite rational algebra & All integral affine curves over $\Q$\\\bottomrule
\end{tabular}
\end{center}

There is also an arithmetic consequence with a single variable entry.
For each number field one fixed tensor, binary away from that entry,
has two consecutive ranks. Along suitable arithmetic progressions the
lower rank occurs on any prescribed computably enumerable set of
indices. Over every completion it occurs everywhere
(Theorem~\ref{chart:tensor}).

\section{Motion of the affine chart}
Factor a rank-two completion as $B_{ij}=r_i c_j$ with two-dimensional row and column
vectors of full collective rank on each side. Its two factorizations differ by
$\mathrm{GL}_2$. Write $P_i=[r_i:1]$ and $\ell_j=[c_j:-1]$. The entry $B_{ij}=1$ specifies
the incidence $P_i\in\ell_j$. Fix this labelled projective configuration. A choice of
affine chart, up to linear change of its two affine coordinates, is a pair consisting of
the origin $o\in\mathbf P^2$ and line at infinity $h\in(\mathbf P^2)^\vee$, with
$h(o)\ne0$. We require $h(P_i)\ne0$ and $\ell_j(o)\ne0$. The resulting completion is the
following regular function of the pair on this open:
\[
 B_{ij}(o,h)=1-\frac{\ell_j(P_i)h(o)}{h(P_i)\ell_j(o)}.
\]
This identity follows in coordinates $o=[0:0:1],h=(0,0,1)$. Each zero pin imposes the
bilinear equation
\[
 h\bigl(\ell_j(o)P_i-\ell_j(P_i)o\bigr)=0.                     \tag{1}\label{eq:charts}
\]
Keep also the open condition of full rank two. Fibres of the map to completions are orbits
of the projective group fixing all labelled points and lines: equality of two normalized
matrices identifies the two full-rank factorizations by a linear change of basis and hence
induces such a projectivity between their charts.

\begin{lemma}\label{zero:chart}
If the labelled configuration has finite projective stabilizer and there are $z\le3$ zero
pins, every component of its admissible chart locus has dimension at least $4-z$. Through
every point of this locus passes a rational or elliptic curve on which the completed
matrix varies. For $z\le2$ one may take a rational curve.
\end{lemma}
\begin{proof}
Each zero gives one equation \eqref{eq:charts} on the four-dimensional
chart space. Over a fixed origin the allowed infinities form an open
of a linear space. If its dimension is positive, take a line.
Otherwise two independent rows determine the infinity by their
cross product. A third imposes only the vanishing of a homogeneous
cubic determinant. Thus the origin varies in the plane or on a curve
of degree at most three. Take a line in the former case and normalize
a reduced component through the point in the latter. The chart open
pulls back to a nonempty open. Finite stabilizer and full rank make the
map to completed matrices quasi-finite, so the resulting curve is
nonconstant.
\end{proof}

\section{The configurations with a projective stabilizer}
A row or column with no prescribed one has a linear space of permissible vectors through
zero once the opposite vectors are fixed, since its pins are homogeneous. At an isolated
completion every such vector vanishes. At a general point of a positive-dimensional
component, if one such vector is nonzero, scaling it already gives a rational curve
through the point. In the remaining case these rows and columns may be omitted and
restored as zero.

Rank at most one gives rational strata: in a rank-one factorization $x_i y_j$ the zero
conditions choose vanishing endpoints, and the unit conditions determine reciprocal
variables along each connected component of the remaining bipartite incidence graph. The
parameters vary independently in multiplicative groups, up to the common rescaling. Rank
zero is rational. We henceforth treat rank two with at least one unit pin on every
retained label.

\begin{lemma}\label{zero:central}
The locus of rank-two completions with positive-dimensional projective stabilizer is
contained in a finite union of subvarieties of $V_M$ dominated by rational parameter
spaces over $\Q(\sqrt{-3})$ when at most three entries are prescribed zero. With at most
two zeros one can take these subvarieties and parameter spaces over $\Q$.
\end{lemma}
\begin{proof}
If there are at most three distinct points and three distinct lines, collapse coincident
rows and columns and impose the union of their pins. This leaves at most a $3\times3$
matrix with independent missing entries. Its sole possible equation is the determinant,
multiaffine in those entries. For a nonzero such polynomial its geometric irreducible
factors are rational over $\Q$ up to scalar: conjugate nonproportional factors depending
on a given variable would give degree at least two in that variable.

Each factor is linear in any variable it uses, with nonzero leading coefficient over the
function field of the others. On the open where this coefficient is nonzero, solve for
that variable. For the conclusions below it suffices that its components are rational over
$\Q$: every isolated point in a multiaffine hypersurface has at most one free coordinate
by dimension, so is rational. A curve component with general point of this coincidence
type is a component of the collapsed scheme since duplicating labels embeds that scheme as
a closed subvariety. The same reasoning works in higher dimension for generic component
coverage.

Suppose there are at least four distinct labelled points; transpose if instead there are
at least four distinct lines. Four points with no collinear triple form a projective frame
and have trivial pointwise stabilizer. Thus some three distinct points lie on one line
$L$. Take a nonidentity projectivity fixing all labels. It is the identity on $L$, hence
has a matrix of the form $aI+v\ell$ for $v\ne0$, where $\ell$ defines $L$.

Its fixed point set is $L\cup\{U\}$, $U=[v]$, and its fixed lines are $L$ together with
all lines through $U$. This description includes $U\in L$. It remains to parametrize the
two exceptional positions and the nondegenerate case. The line $L$ is not the chart
infinity, since it contains affine labelled points.

Suppose first that the chart origin does not lie on $L$ and $U$ is a finite point outside
$L$. By a linear change of chart coordinates write $L:y=1$ and $U=(c,d)$ with $d\ne1$.
Each ordinary row is $(s_i,1)$. Each ordinary line through $U$ meeting $L$ at a finite
abscissa $s_j$ has normalized column
\[
    (a_j,1-a_js_j),\qquad
                   a_j=\frac{1-d}{c-ds_j}.
\]
Its denominator is nonzero whenever the normalized column exists. The additional
possibility of a parallel line has column $(0,1/d)$, available for $d\ne0$. It has no zero
pairing with an ordinary row. The axis column is $(0,1)$, and the centre row is $(c,d)$
when present. Centre rows have unit pairing with pencil columns and axis columns have unit
pairing with ordinary rows; pairing the two exceptions gives $d$. Thus the only conditions
apart from open inequalities and the possible fixed condition $d=0$ are
\[
              s_j=s_i\quad\text{at a unit pin},\qquad
              s_j=c+\lambda s_i\quad\text{at a zero pin},
              \qquad\lambda=1-d\ne0.                               \tag{2}\label{eq:cycle}
\]
In \eqref{eq:cycle} coincident labels are allowed. Merge the equality slots and regard the
remaining pins as the directed edges of a graph. It has at most three edges. For
$\lambda\ne1$ put $u_i=s_i-c/(1-\lambda)$; an edge is $u_j=\lambda u_i$. On each connected
component all $u_i$ vanish or all are nonzero. A spanning tree expresses its nonzero $u_i$
as Laurent monomials in $\lambda$ times one free root value.

A nontree edge imposes $\lambda^e=1$, with $e$ the signed length of its fundamental cycle.
Thus $|e|\le3$ (and $|e|\le2$ with two zeros). If any nonzero $e$ occurs, the permitted
$\lambda$ lie in $\Q(\sqrt{-3})$; otherwise it remains free. The centre abscissa $c$ and
all root values are free parameters subject to opens. For $\lambda=1$ an edge is a
translation by $c$, so the corresponding additive equations are linear over $\Q$. This
proves the stated parametrization in this case, including the prescribed value $d=0$.

If the origin lies on $L$, choose $L$ as the first coordinate axis. Rank two requires a
finite labelled centre off $L$ because all other row vectors are collinear through zero.
Make it $(0,1)$ by a linear basis change. No normalized column represents $L$. Every
pencil column has the form $(t_j,1)$, and ordinary pairings are $s_it_j$ with row
$(s_i,0)$. If the origin is off $L$ and $U$ is at infinity outside $L$, send its direction
to the vertical and $L$ to $y=1$.

The pencil columns then have form $(t_j,0)$ and the axis column is $(0,1)$. Again the
ordinary pairings are $s_it_j$. In both situations one chooses the zero coordinates and
solves the multiplicative unit equations along a bipartite graph; every nonempty stratum
is rational over $\Q$.

Finally suppose $U\in L$. If $L$ contains the chart origin all rows are proportional. If
$U$ is at infinity all columns are proportional, since the pencil lines are parallel to
$L$. Otherwise $L:y=1$ and $U=(c,1)$, with columns $(t_j,1-ct_j)$. The entries are
$1+(s_i-c)t_j$. Once the vanishing endpoints of the products have been specified, the
remaining equations prescribe the product $-1$. They again have rational parametrizations
over $\Q$.

All label choices and coincidence partitions are finite in number. Rational parameter
spaces here may be restricted to nonempty open subsets. These suffice to parametrize every
listed realization, and in the small collapsed case to dominate its components.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{zero:main}(i) and (ii)]
At an isolated geometric rank-two completion the chart lemma forces a positive-dimensional
projective stabilizer. If a rational stratum maps to this isolated point, irreducibility
and the fact that the point is both open and closed force its image to be that one point.
In the parametrizations of Lemma~\ref{zero:central} a constant coordinate is in the field
of constants. The rank-one and collapsed cases were treated directly. Sharpness follows from Theorem~\ref{chart:cycloring} with $n=3$,
which gives the entire ring $\Z[\lambda]/(1+\lambda+\lambda^2)$.

For the covering assertion take a general point of a component away from the other
components. Finite stabilizer gives a rational or elliptic curve through the point by
Lemma~\ref{zero:chart}. Otherwise the component is dominated by a rational parameter space
after the finite stratification, hence is covered by rational curves if
positive-dimensional. A curve dominated by a curve of genus at most one has genus at most
one in characteristic zero.

A smooth projective variety covered by such curves cannot be of general type: take a
covering family, normalize its general curve and cut the parameter space to obtain a
generically finite dominant evaluation. A smooth model of the total family would inherit
general type from the target, yet its canonical bundle on a general curve fibre has
nonpositive degree. Such a bundle cannot be big. Existence of a covering family follows
also by the countable collection of Hilbert polynomials over $\mathbb C$ and normalization
over a stratification of each Hilbert scheme.
\end{proof}

\section{All elliptic birational types over the algebraic numbers}
\begin{proof}[Proof of Theorem~\ref{zero:main}(iii)]
Take three labelled points $e_1,e_2,e_3$ of a projective coordinate frame and three lines
with coefficient rows
\[
                 T=\begin{pmatrix}1&0&1\\0&1&1\\-t&-t&1\end{pmatrix}.
\]
Put the three zero pins between $e_i$ and row $i$ of $T$. We will require
$t(2t+1)(t+1)\ne0$. For origin $o=[x:y:z]$ write $u_i=(To)_i$. On the open $u_1u_2u_3\ne0$
equation \eqref{eq:charts} gives $h=[1/u_1:1/u_2:1/u_3]$ and
\[
 \frac{x}{u_1}+\frac{y}{u_2}+\frac{z}{u_3}=1.
\]
After homogenization this is the plane cubic
\[
        (t(x+y)-2z)xy-(t+1)(x+y)z^2=0.                         \tag{3}\label{eq:plane}
\]
On $z=1$ put $u=x+y$, $v=x-y$ and $Y=(tu-2)v/t$. The equation becomes
\[
             Y^2=u(u-2/t)(u+2)(u-2-2/t).
\]
The four distinct branch points $-2,0,2/t,2+2/t$ have cross-ratio
\[
                  \lambda=\frac{(t+1)^2}{2t+1}.
\]
Every $\lambda\in\overline{\Q}\setminus\{0,1\}$ arises from the quadratic equation
$(t+1)^2=\lambda(2t+1)$, and none of its roots is an excluded parameter. By the Legendre
model every geometric elliptic curve over $\overline{\Q}$ is obtained. In particular
\eqref{eq:plane} is an irreducible smooth plane cubic: the displayed birational
transformation on a dense open gives geometric genus one and there are no components among
the excluded lines.

Start with an ordered projective frame. A join adds a column with
two unit pins, a meet a row with two unit pins. Each is unique on
the open where it has an affine normalization. Take the first two
frame points as axis directions and the last two as $(0,0),(1,1)$.
Horizontal, vertical and slope $-1$ lines transfer scalars between
axes and add them. Incidence of $(a,u)$ with the line through
$(0,0),(1,b)$ imposes $u=ab$. Negation uses addition to zero.
Each join or meet uses distinct input labels even at coincident
scalar values.

Impose the minimal polynomial of $t$ by these gates and the output
incidence with the vertical axis. Each root is simple. The third
specified line joins $(1/t,0)$ and $(0,1/t)$, using a gate for
$t(1/t)=1$. The other two use the axis directions. Before imposing
the zeros, the open for a chosen root is precisely the space of
admissible charts. The unique projectivity taking the ordered
frame to its labelled position gives the regular inverse.

On \eqref{eq:plane} the excluded origins lie on finitely many fixed
lines or on $h(P)=0$ for a fixed point $P$. Clearing $u_1u_2u_3$
in the latter gives a nonzero quadratic since $T$ is invertible.
None contains the irreducible cubic, and $h(o)\ne0$ by construction.
The chart open is therefore nonempty. Its closure is the required
component.

For $t=1$ use the frame, $(1,0),(0,1)$, the slope-one direction
and $(-1,0),(0,-1)$. The axes, line at infinity, three joins
from the fourth frame point, two slope-one parallels and three
zero-pin lines give $32$ unit pins. The cross-ratio $4/3$ gives
$j=35152/9$.

\[
\setcounter{MaxMatrixCols}{11}
\setlength{\arraycolsep}{3.4pt}
\begin{pmatrix}
1&*&1&*&1&*&*&*&0&1&*\\
*&1&1&1&*&*&*&*&1&0&*\\
1&1&*&*&*&1&*&*&*&*&0\\
*&*&*&1&1&1&*&*&*&*&*\\
1&*&*&1&*&*&*&1&*&*&1\\
*&1&*&*&1&*&1&*&*&*&1\\
*&*&1&*&*&1&1&1&*&*&*\\
1&*&*&*&*&*&1&*&1&*&*\\
*&1&*&*&*&*&*&1&*&1&*
\end{pmatrix}
\]
Stars are independent unspecified entries.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[Arithmetic at three zeros]\label{q:three}
Is rational solvability of the rank-two completion equations
decidable for binary matrices with at most three prescribed zeros?
Two zeros admit the integral specialization of
Theorem~\ref{chart:twozeros}, and four admit the rational
universality of Theorem~\ref{chart:one}. In the intermediate case
one must control rational points on the components and on their
intersections. The covering curves in Theorem~\ref{zero:main}
are geometric.
\end{question}

\section{Rank two with uniquely determined completions}\label{sec:chart}
Let $X$ be an affine scheme over $\Q$ given by polynomial equations
in $n$ designated coordinates. We now fix the chart, using exactly
one more zero than in the elliptic construction. A prescribed identity minor
forces the rank to be two over every field at every point.

\begin{theorem}\label{chart:one}
In time polynomial in an arithmetic-circuit presentation of $X$ one can construct a
binary-prescription matrix $M$ with a pinned $I_2$, a column $j$ and designated rows
$i_1,\dots,i_n$ such that
\[
       V_M\longrightarrow X,\qquad B\longmapsto (B_{i_1j},\ldots,B_{i_nj})
\]
is an isomorphism onto a principal open $D(G)\subset X$. For every formally real field
$K$, $G$ is nonzero at every point of $X(K)$. In particular every prescribed rational or
real solution has one and only one completion, and the real solution spaces are isomorphic
by regular maps on these real loci. One can prescribe any of the designated entries as
parameters, without changing the matrix pattern or any of its other pins. Only four zero
pins are needed. They occupy distinct rows and columns of a fixed $4\times4$ block. All
other prescribed entries are ones.
\end{theorem}

\begin{proof}
A pinned $I_2$ identifies a completion with its pivot rows and
columns. Each other entry is their scalar product by a bordered
$3$-minor. Our first step fixes a frame by four zero pins. We then
bound the wire values so that the entire construction fits in one
affine chart over every ordered field.

\smallskip\noindent\emph{The frame.}
Start with the two pivot rows and columns. Add $(1,1)$ as a row by two unit pairings, then
$(1,-1)$ as a column by pairings $0,1$ against that row and $e_1$. Add $(2,1)$ as a row by
unit pairings with this column and $e_2$. Then $(-1,2)$ is a column by pairings $0,1$
against $(2,1),(1,1)$. These four steps use the only zeros besides the two pivot zeros, at
positions $(0,1),(1,0),(2,2),(3,3)$ in zero-based indices. Close the two sets of vectors
under unit intersections
\[
 J((a,b),(c,d))=((d-b)/(ad-bc),(a-c)/(ad-bc))
\]
on distinct independent pairs of the opposite sort. Write $P_1,P_2$ for the pivot rows.
The following table gives each required row on the left and the two columns defining it on
the right.
\[
\begin{array}{c|c|c}
P_3=(-3/8,1)& (0,1)&(-4,-1/2)\\
E=(-1/4,7/8)&(-1/2,1)&(-4,0)\\
2P_1=(2,0)&(1/2,1/2)&(1/2,1/3)\\
2P_3=(-3/4,2)&(0,1/2)&(-4,-1)\\
-P_1^{\rm sc}=(2/9,-8/9)&(1/2,-1)&(5/2,-1/2)
\end{array}
\]
For a finite verification, let $D(S)$ be the set of all $J(u,v)$ for independent $u,v\in
S$ with both output coordinates of absolute value at most four and reduced denominator at
most eight. Starting with the four rows $R$ and columns $C$, iterate
\[
 R\gets R\cup D(C),\qquad C\gets C\cup D(R)
\]
in this order, using the enlarged $R$ in the second assignment. From the four seeds in
each sort the first five stage sizes are $(5,6),(7,9),(12,19),(38,124),(997,7863)$; the
last column set contains every displayed column.

\smallskip\noindent\emph{Bounded coordinates.}
Replace arithmetic circuits by equations on their wires, so that projection to the inputs
is an isomorphism onto $X$. Integer coefficients use doubling and addition from $0,1$ (and
negation); clear rational denominators first. Let $x=(x_1,\ldots,x_N)$ include all wires.
Set $D=1+\sum x_i^2$ and introduce
\[
  a_i=2x_i/D,\qquad b=(\sum x_i^2-1)/D,\qquad w=1-b .
\]
On the principal open where $D$ is invertible these are coordinates on
\[
      \sum_i a_i^2+b^2=1,\qquad b\ne1,
      \qquad x_i=a_i/w .
\]
This follows from $w^2+\sum a_i^2=2w$ and is an isomorphism of schemes. Homogenize each
wire equation separately: addition becomes $a_i+a_j=a_k$, multiplication becomes $a_i
a_j=w a_k$, and a constant one becomes $a_k=w$. Over any ordered field $|a_i|,|b|\le1$ and
$0<w\le2$. During evaluation of the sphere equation every partial sum of squares is at
most one on its solution locus. These bounds are independent of the circuit size.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.05]
\draw[black!35,->] (-1.5,0)--(1.7,0) node[right]{$a$};
\draw[black!35,->] (0,-1.15)--(0,1.22) node[above]{$b$};
\draw[teal,thick] (0,0) circle(1);
\draw[copper,thick] (0,1)--(1.65,-.65);\fill (1,0) circle(1.5pt);
\node[anchor=west] at (1,.17){\scriptsize $(a,b)$};
\fill (0,1) circle(1.5pt);
\node[anchor=east] at (-.08,.96){\scriptsize $(0,1)$};
\node[align=left,anchor=west] at (2.55,.36){$a_i=2x_i/D,\quad w=2/D$};
\node[align=left,anchor=west] at (2.55,-.28){$P_{v_i}\cdot C_b=a_i/w=x_i$};
\end{tikzpicture}
\caption{Stereographic coordinates bound every wire in any ordered field. One calibrated column returns the unbounded values. The one-wire diagram uses the point $(a,b)=(1,0)$.}
\end{figure}

\smallskip\noindent\emph{One chart for all ordered fields.}
We give the incidence construction to specify exactly where its inverses are regular. In
$\mathbf P^2$ use the coordinate frame $P_1,P_2,P_3$ and $E=[1:1:1]$. In the affine plane
with $P_3$ at the origin, $P_1,P_2$ are the horizontal and vertical directions. Use the
horizontal and vertical lines through $E$ to construct the unit axis points and their
joining direction $J=[-1:1:0]$. Represent $s$ by $P_s=(s,0)$, writing $P_1^{\rm sc}$ for
the scalar one to distinguish it from the direction $P_1$.

Its join with $J$ meets the vertical axis at $(0,s)$. Horizontal and vertical lines yield
$A_{s,t}=(s,t)$. To impose $s+t=u$, put $P_u$ on the line of direction $J$ through
$A_{s,t}$. To impose $st=u$, put $A_{s,u}$ on the line through $P_3$ and $A_{1,t}$.
Equality of wire labels or a zero output can be enforced by sharing the scalar point or a
constant label.

For the matrix coordinates make the absolute projectivity
\[
 [x:y:z]\longmapsto [x-3z:8z-y:x-y+8z].
\]
The four frame rows are exactly the calibrated $P_1,P_2,P_3,E$. In these coordinates
$P_1,P_2$ are $e_1,e_2$. Every labelled point is an affine row $[u:v:1]$ and every
labelled line a column $[h:k:-1]$. Each required incidence prescribes the entry $uh+vk=1$.
Use the calibrated rows $2P_1$ and $2P_3$. All scalar rows lie on the image of the
original horizontal axis, an affine line missing the new origin. For any forbidden scalar
row $Q$ on that line, attach a column with \emph{unit} pairings against $P_s$ and $2Q$.

At $P_s=Q$ the requirements are inconsistent. Otherwise the two rows are independent,
since a ray through the chart origin meets this affine line only once, so the column
exists uniquely. Use this unit-pair construction with $Q=P_1$, the original horizontal
direction now in the chart, for every $s$. On $P_b,-P_1^{\rm sc}$ attach one shared column
$C_b$ with two unit pairings, enforcing $b\ne1$. Here $-P_1^{\rm sc}$ is the negative of
the affine matrix row of the scalar one, which we calibrate once. The frame labels already
have their prescribed positions.

A meet or join in this circuit is between distinct normalized geometric labels, including
at zero or repeated input values. A line through two of the chart points is uniquely
determined by the two unit pins whenever it avoids the chart origin; a point at the
intersection of two chart lines is uniquely determined whenever the intersection avoids
the chart infinity. Conversely, if the two original labels are distinct, existence of the
affine vector with both required unit pairings forces the corresponding two opposite
vectors to have nonzero determinant.

Thus there are no additional components from coincident circuit labels.
Scheme-theoretically these determinants are units on the described open (and on the matrix
scheme, by testing all residue fields). The dual probes are then fixed by the inverse
two-by-two matrices. This proves, block by block and over arbitrary $\Q$-algebras, that
the resulting completion scheme is the chart-avoidance open of the bounded wire scheme.

\smallskip\noindent\emph{Reading the original coordinates.} Put $c=1/8$. For each designated coordinate set $2h_i=a_i+w$ and introduce a scalar $v_i$ satisfying
\[
    T_i=1+c(h_i+b),\qquad v_iT_i=T_i-(1+c)h_i .
\]
Force $c$ as a scalar by three doublings ending at one. Require $T_i\ne0$ by two unit
pairings against its scalar point and $2P_3$. This gives the principal open where the new
gate has a unique solution. On an ordered solution $-1/4<h_i<5/4$ since $(a_i-b)^2\le2$
and $2h_i=1+a_i-b$. Therefore $27/32<T_i<41/32$. If $h_i<0$, the formula gives
$1<v_i<4/3$; if $h_i\ge0$ it gives $-2/3<v_i\le1$. All scalar intermediates have absolute
value at most $5/2$, including $2h_i$, $b+h_i$ and $T_i-(1+c)h_i=1+cb-h_i$. Along the
scalar axis the normalized point vector is
\[
       P_s=\big((s-3)/(8+s),8/(8+s)\big).
\]
Consequently interpolation at $P_b,P_1^{\rm sc}$ gives
\[
 P_s\cdot C_b=-1+2\frac{s-1}{b-1}\frac{8+b}{8+s}.
\]
The equation for $v_i$ implies $P_{v_i}\cdot C_b=-1+2h_i/w=a_i/w=x_i$. These entries can
be left free or pinned to parameters. The arithmetic, fixed frame and all auxiliary labels
remain the same.

\smallskip\noindent\emph{Avoidance.} The chart infinity $x-y+8z=0$ avoids every finite labelled point on an ordered solution, since its affine coordinates have absolute value at most $5/2$. It also avoids the three labelled directions $P_1,P_2,J$. The chart origin $(3,8)$ lies on none of the horizontal or vertical lines with bounded intercepts, the lines $x+y=d$ with $|d|\le5$, the lines $y=tx$ with $|t|\le5/2$, or the original line at infinity. These exhaust the circuit's lines. All scalar distinction probes use pairs on the original horizontal axis, which avoids the new origin. Every chart condition is the nonvanishing of an explicit polynomial on the original wire scheme after the denominators above have been cleared. Thus one product $G$ describes the final principal open. Each formally real field admits an ordering, so $D$, all $T_i$ and $G$ are nonzero at all its points. The circuit uses a constant number of labels per gate, in addition to a fixed calibration, proving the complexity statement. Every incidence after the initial calibration has value one.
\end{proof}

\begin{corollary}\label{chart:manifolds}
Every closed smooth manifold is diffeomorphic to the full real rank-two completion locus
of a single finite binary partial matrix. Every affine rational polynomial system has
precisely as many rational rank-two completions as rational solutions, including for
infinite or empty solution sets.
\end{corollary}
\begin{proof}
Use a nonsingular real algebraic model defined over $\Q$ for the manifold, by the rational
Nash--Tognoli theorem of Ghiloni and Savi or Savi's relative theorem \cite{chart:Savi}.
The regular maps of Theorem~\ref{chart:one} are inverse diffeomorphisms on the real loci.
The rational point count follows from the same inverse maps over $\Q$.
\end{proof}

\begin{corollary}\label{chart:fundamental}
Every finitely presented group is the fundamental group of a connected, compact, smooth,
four-dimensional real binary rank-two completion locus. Even under those promises, simple
connectivity of the full completion locus is undecidable.
\end{corollary}
\begin{proof}
A finite presentation gives a closed smooth connected four-manifold with that fundamental
group: attach one-handles to a five-ball for its generators and two-handles along disjoint
embedded loops for its relations, and take the boundary. The boundary has the same
fundamental group by the dual handle decomposition (all relative handles have index at
least three). Apply Corollary~\ref{chart:manifolds}. For effectivity, enumerate rational
polynomial systems having a compact connected nonsingular real locus of dimension four.

One can test compactness and local dimension by real quantifier elimination and compute
connected components by semialgebraic triangulation. For nonsingularity one may require
Jacobian rank equal to the codimension at each real point; the rational nonsingular models
in \cite{chart:Savi} admit such defining equations. A triangulation produces a finite
presentation of its fundamental group. In parallel search through finite Tietze
transformations to the given presentation.

Existence of a model ensures termination, after which the effective matrix construction
applies. A decision procedure for these loci would thus decide triviality of finite group
presentations, contrary to the Adian--Rabin theorem.
\end{proof}

\begin{proposition}\label{chart:cover}
For arbitrary affine finite-type $X/\Q$, there is an explicit finite Zariski open cover of
$X$ by schemes individually isomorphic to binary rank-two completion schemes. In
particular every integral $X$ is birational over $\Q$ to one such scheme, including when
$X(\mathbb R)$ is empty. Each local ring of $X$, with its residue field and completion,
appears without any formally smooth variables.
\end{proposition}
\begin{proof}
Write the equations as an arithmetic circuit with wire variables $x_i$,
using only $0,1$, addition and multiplication. For a nonzero dyadic
$\delta=2^{-n}$ represent $x_i$ by $a_i=\delta x_i$. The scaled
equations are
\[
 a_i+a_j=a_k,\qquad a_i a_j=\delta a_k,\qquad
 a_{\rm one}=\delta,\quad a_{\rm zero}=0 .
\]
Use a common output for the two products. Halving is the equation
$u+u=v$, so $\delta$ requires only $n$ additions. These substitutions
are isomorphisms on the wire schemes over $\Q$.

In the fixed chart, all the halving steps use rational scalars in
$[0,1]$. For each geometric point of $X$ the remaining labels are
polynomial in $\delta$ before changing chart. At $\delta=0$ every
scaled wire and product vanishes. The joins, meets and distinction
tests are then defined, since the zero configuration uses only the
fixed directions and the scalars zero and one. Thus only finitely
many values of $\delta$ fail at that point. Each successful chart
gives a principal open with unique reconstruction, including over
nonreduced algebras.

These opens cover $X$. One can sum the degrees in $\delta$ of the
avoidance polynomials and try one more distinct dyadic value than
this sum. Halving requires no further exclusions. Any nonempty chart
on an integral $X$ is dense, and an open immersion preserves the
local ring at every point of its image.
\end{proof}

\begin{theorem}\label{chart:grid}
For every affine finite-type $X/\Q$ there is one binary rank-two matrix whose completion
scheme is a disjoint union of principal opens $U_j\subset X$ forming a Zariski cover. The
forgetful map to $X$ reads the designated coordinates in one column and is surjective on
points over every characteristic-zero field. The number of sheets $m$ may be chosen so
that every point has more than $m/2$ lifts, and every point over a formally real field has
precisely $m$ lifts.

The same four calibration zeros suffice. One may instead use one free parameter, in which
case the completion scheme is an open in $X\times\mathbb A^1$ with cofinite fibres. All
these maps respect subsequent pinning of any designated original entries.
\end{theorem}
\begin{proof}
Adjoin a free wire $z$ before stereographic projection and a literal
scalar $z$ afterwards, with the gate $zw=a_z$ of slope $w$. Fix a
geometric point of $X$. On its parameter line
\[
 D=D_0+z^2,\qquad w=2/D,\qquad b=1-w,\qquad a_z=zw.
\]
At infinity all $a_i$ tend to zero and $b$ to one. The partial sums
and readout gates have rational limits in the bounds of
Theorem~\ref{chart:one}. The sole degenerating distinction test
$b\ne1$ holds generically because $w\ne0$ in the function field.
The new vertical $x=z$ avoids $(3,8)$ generically, while the
horizontal $y=a_z$ and the line of slope $w$ tend to the axis.
At $(z,0)$ and $(z,a_z)$ the expression $x-y+8$ has leading term
$z$. This proves the cofinite-fibre assertion.

Clear denominators in the chart tests and sum their degrees in $z$,
obtaining a uniform bound $H$ on the number of excluded values.
It is linear in the number of normalized gates: each gate is of
bounded size, the readouts have bounded degree, and the partial sums
have common denominator $D^2$.

Choose $m>2H$ distinct dyadic $z_j\in(0,1)$ and impose
$\prod_j(z-z_j)=0$. Halving and addition construct the constants
inside $[0,2]$. At every root all partial products have absolute
value at most one, so these additional gates introduce no exclusions.
The Chinese remainder theorem splits the resulting open into its
$m$ slices, with at least $m-H>m/2$ lifts over each point. For an
ordered field all $m$ values satisfy the original bounds. The readout
column is unchanged, so the construction commutes with pinning.
\end{proof}

\begin{corollary}\label{chart:motives}
Every finite-type $\Q$-variety $Y$ has a finite stratification whose strata are each
isomorphic to an entire binary rank-two completion scheme. Consequently one has a positive
decomposition in the Grothendieck ring
\[
                    [Y]=\sum_i[V_{M_i}].
\]
For a model of $Y$ over the integers outside finitely many primes one has, after enlarging
that finite set,
\[
  \#Y(\mathbb F_{p^r})=\sum_i\#V_{M_i}(\mathbb F_{p^r}) \qquad (r\ge1).
\]
Thus its local zeta function at every such prime is the product of the corresponding
rank-two completion zeta functions. Its alternating compactly supported $\ell$-adic
cohomology class is the sum of those of the strata, as a virtual Galois representation.
\end{corollary}
\begin{proof}
Choose a nonempty affine open inside each irreducible component, avoiding the other
components. Proposition~\ref{chart:cover} gives a nonempty open of each of these affines
isomorphic to one full completion scheme. The complement has smaller dimension, so
induction produces the stated disjoint stratification; the zero-dimensional step is
immediate as well. The scissor relation and the compactly supported localization sequence
give the first and last identities.

All the strata, complement embeddings and isomorphisms of finite presentation spread
simultaneously after finitely many primes are inverted. Counting the resulting disjoint
union on every finite residue extension gives the middle identity and its zeta-function
form. For comparison, Belkale and Brosnan establish a motivic universality theorem for
graph hypersurfaces \cite{chart:BBmotives}. Here the rank-two presentation gives the
strata themselves.
\end{proof}

\begin{corollary}\label{chart:finite}
Every finite-dimensional commutative $\Q$-algebra $B$ is the coordinate ring of a binary
rank-two completion scheme over $\Q$, including with its full nilpotent structure. For
every $\Q$-algebra $R$ the rank-two completions then identify naturally with
$\operatorname{Hom}_{\Q\text{-alg}}(B,R)$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{chart:cover} to $\operatorname{Spec}B$.
Its geometric support is finite. A single dyadic value avoids the
union of the exceptional sets, so its principal open contains every
point. The element inverted is a unit in $B$, even in the presence of
nilpotents. The assertion on $R$-points follows by representability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{zero:main}\textup{(iv)}]
The field $\Q(\sqrt2)$ is excluded by (i), and a curve of genus
two by (ii). Theorem~\ref{chart:one} fixes the four zero positions
once and for all. Proposition~\ref{chart:cover} gives a dense open
for each integral variety, and Corollary~\ref{chart:finite} retains
the full scheme structure for finite algebras.
\end{proof}

\begin{corollary}\label{four:formal}
Four is the least number of zero pins with which every local ring of
a finite-type $\Q$-scheme, together with its residue field and all its
infinitesimal neighbourhoods, occurs at a point of a completion scheme.
\end{corollary}
\begin{proof}
A chart of Proposition~\ref{chart:cover} containing the point induces
isomorphisms modulo every power of its maximal ideal. Conversely,
a point with local ring $\Q(\sqrt2)$ is closed by finiteness of the
residue extension and isolated by the dimension of the local ring.
Its geometric points contradict Theorem~\ref{zero:main}\textup{(i)}.
\end{proof}
\section{A tensor with one varying entry}

\begin{theorem}[Arithmetic images of one column]\label{chart:arithmetic}
Let $K$ be a number field and $S\subseteq\Z^d$ a computably
enumerable set. There is a binary matrix with four zero pins in
a matching and $d$ marked unpinned entries of one column such that
the image of its rank-two completions in these entries is exactly
$S$ over $K$ and over $\Q$. Over each completion $K_v$ the image
is all of $K_v^d$. The same holds over every $\Q_v$.
\end{theorem}
\begin{proof}
By the Davis--Putnam--Robinson--Matiyasevich theorem, write $S$
as the projection of the integer solutions of a finite system.
Impose integrality on every coordinate and witness by a fixed
Diophantine definition of $\Z$ in $K$
\cite[Theorem~A and \S4.4]{chart:BB}. To see why rational witnesses
suffice, expand the auxiliary variables of this definition in a
$\Q$-basis of $K$, set the coefficients of the resulting equations
equal to zero and clear denominators. An integer input admits
rational coordinate witnesses. A solution over $K$ recombines
to a witness in the original definition. Thus the new system has
image $S$ both over $\Q$ and over $K$.

Choose distinct primes $\ell,m$ unramified in $K$, with
$\ell\equiv1\bmod 8$ and $m\equiv1\bmod 8\ell$, by Dirichlet's
theorem. Put
\[
 h(Z)=(Z^2-\ell)(Z^2-m)(Z^2-\ell m).
\]
Each radicand has odd valuation somewhere in $K$. Yet $h$ has a
root in every $\Q_v$. At $2$ and infinity use $\ell$, at $\ell$
use $m$, and at $m$ use $\ell$ by quadratic reciprocity.
At any other prime at least one radicand is a nonzero square
modulo the prime, so Hensel's lemma applies.

Multiply all equations by the same $h(Z)$. This keeps both global
images and permits all local values. Apply Theorem~\ref{chart:grid}
with the indicated $d$ coordinates. The prescribed identity minor
excludes rank one.
\end{proof}

\begin{corollary}\label{chart:unary}
For any number field $K$, one fixed partial matrix with four
prescribed zeros, all other fixed pins one and one integer input
has computably enumerable complete rank-two feasibility over $K$
and over $\Q$. Every input gives a rank-two completion at every
place of both fields.
\end{corollary}
\begin{proof}
Mark one entry for a computably enumerable complete subset of the
positive integers in Theorem~\ref{chart:arithmetic}.
\end{proof}

\begin{theorem}[Every enumerable rank pattern on one line]\label{chart:tensor}
For any number field $K$ there are a binary three-tensor $T$, a
coordinate tensor $E$ at a zero entry of $T$, and an integer $r$,
all fixed, with the following properties. Set $T(t)=T+tE$.
\begin{enumerate}
\item The rank of $T(t)$ is $r$ for every $t$ in every completion
of $\Q$ or $K$, and for every parameter over every algebraically
closed field of characteristic zero.
\item Over $K$ the only ranks are $r,r+1$. On rational parameters
the ranks over $K$ and $\Q$ coincide.
\item For every computably enumerable $S\subseteq\mathbb{N}_0$ there
is an $e\ge0$ such that for all $n\ge0$
\[
 \operatorname{rank}_{K}T\big(2^e(2n+1)\big)=
 \begin{cases}r&n\in S,\\r+1&n\notin S.\end{cases}
\]
Conversely every lower-rank index set on an integer arithmetic
progression is computably enumerable.
\end{enumerate}
\end{theorem}
\begin{proof}
Enumerate the computably enumerable sets $S_e\subseteq\mathbb{N}_0$.
Apply Theorem~\ref{chart:arithmetic} to
\[
 B=\{0\}\cup\{2^e(2n+1):e\ge0,\ n\in S_e\}.
\]
Prescribe the marked entry to be $t$. Let $A(t)$ have these
prescriptions and zeros in the $b$ remaining holes. Take as slices
of $T(t)$ the matrix $A(t)$ and the $b$ matrix units $E_j$ at
the holes. The substitution argument of \cite{chart:Shitov} gives, over any field $F$,
\[
 \operatorname{rank}_F T(t)=b+
 \min_{x\in F^b}\operatorname{rank}_F
                 \left(A(t)+\sum_j x_j E_j\right).
\]
Indeed, a minimizing completion and the matrix units span all the
slices, giving the upper bound by decomposing the completion.
Conversely, write the slices in terms of the rank-one matrices
of a tensor decomposition. The $b$ rows of coefficients expressing
the independent units have an invertible $b$-column minor. Adding
a linear combination of those rows to the first row cancels those
$b$ columns, proving the lower bound.

Take $r=b+2$. The pinned identity gives this lower bound, attained
over the completions for all parameters and over $K$ exactly on
$B$. Over an algebraically closed field of characteristic zero a
root of $h$ again gives rank two in the matrix problem for every
parameter. The tensor attains rank $r$ over $\Q$ at zero, so the rank-one change $tE$ gives the
upper bound $r+1$ everywhere. Unique factorization at two proves
the progression formula. Enumeration of decompositions over the
number field proves the converse.
\end{proof}

The same rank formula at rational parameters holds simultaneously
over every commutative $\Q$-algebra $A$ admitting a unital map to
$K$, with rank defined by sums of pure tensors. Indeed the maps
$\Q\to A\to K$ bound the rank between two equal values. In
particular every nonzero finitely generated $\Q$-algebra admits
such a tensor by taking a number field residue.

\begin{corollary}[Several parameters in one fibre]\label{chart:fibre}
Let $K$ be a number field and $\varnothing\ne S\subseteq\Z^d$
computably enumerable. Vary $d$ entries in a single column of a
single slice of an otherwise binary tensor. The tensor can be chosen
to have rank $r$ on $S$ and $r+1$ on $K^d\setminus S$, with rank
$r$ everywhere locally and geometrically.
\end{corollary}
\begin{proof}
Use the $d$ marked entries of Theorem~\ref{chart:arithmetic} in
the slice construction. The difference from any parameter in $S$
is supported on a single fibre, hence has rank at most one.
\end{proof}

\begin{corollary}[Rank decisions and heights]\label{chart:rank-hard}
The line in Theorem~\ref{chart:tensor} can be chosen so that the
following problems over $\Q$ and over $K$ are $\Pi^0_2$-complete. They ask whether every term along a given progression has rank $r$, and
whether two progressions have equal lower-rank index sets. Even on
integer parameters of rank $r$ there is no computable bound in the
input size on the least height of a length-$r$ decomposition.
\end{corollary}
\begin{proof}
Use a standard effective enumeration by Turing machines.
The progressions $2^e(2n+1)$ have index sets exactly $S_e$.
To test totality take $S_e$ to be a machine domain. Equality
with the full set tests the same property. The upper bounds follow
by writing membership as existence of a decomposition, and
inclusion as the requirement that every witness have a matching
witness. Measure height by the largest absolute numerator or positive
denominator in reduced rational coordinates of the factors in a
fixed field basis. A computable bound would allow finite search
and decide the universal membership problem.
\end{proof}

\section{Field dependence and cyclotomic rings}\label{chart:cyclesec}
For a binary partial matrix all columns and rows with no prescribed one can be set to
zero. The remaining zero pins distinguish projective nonincidences. With two such pins
there is an integral specialization valid in all cases.

\begin{theorem}\label{chart:twozeros}
If a binary partial matrix with at most two prescribed zeros has a completion of rank at
most two over any field, it has an integral completion of rank at most two with entries in
$\{0,1,2\}$. Three zero pins suffice for field dependence in characteristic zero, on a
matrix with four rows and four columns.
\end{theorem}
\begin{proof}
Remove rows and columns without a prescribed one. A width-two factorization gives each
remaining row a projective point $[u:v:1]$ and each column a line $[h:k:-1]$. A unit pin
gives an incidence and a zero pin a nonincidence. Choose a point $R$ on all the zero-pin
lines; any two projective lines intersect. Each point $P\ne R$ has a direction given by
the line $RP$. Each line through $R$ has its own direction.

On the directions make a graph with one edge for each required nonincidence, joining the
direction of $P$ to that of the zero-pin line. There is no loop. At most two edges occur,
so two colours suffice. Send $R$ to $(1,1)$ and every other point to the unit vector for
its colour. Send lines through $R$ to the unit vector for their colour and the other lines
to $(1,1)$. For an incident pair through $R$ the unit pairing follows by colour agreement
or by the assigned vector at $R$.

For an incident pair away from $R$ the column is $(1,1)$ and the point a unit vector. Each
zero pin has two different unit vectors. These pairings over the integers meet all
prescriptions. Restore the removed zero rows and columns. The case of three zeros follows
from the next result at $n=3$.
\end{proof}

\begin{theorem}\label{chart:cycloring}
For $n\ge2$, take rows $P_0,\dots,P_{n-1},P_*$ and columns $L,\ell_1,\ldots,\ell_n$. Pin
$P_iL=1$ for all $i\ne *$ and, with the indices on $P_i$ taken modulo $n$, pin
\[
              P_i\ell_i=P_*\ell_i=1,\qquad P_{i-1}\ell_i=0 .
\]
Over $\Z$ the entire rank-two completion scheme has coordinate ring
\[
                  \Z[\lambda]/(1+\lambda+\cdots+\lambda^{n-1}),\qquad
                  \lambda=1-P_*L.
\]
In particular the prime cycle $n=p$ represents the ring of cyclotomic integers
$\Z[\zeta_p]$. Over every field the minimum rank is two when the displayed polynomial has
a root and three otherwise.
\end{theorem}
\begin{proof}
The two rows $P_0,P_1$ and columns $\ell_1,L$ give a unimodular minor. Use these columns
as standard coordinate functionals. Then $P_i=(s_i,1)$, $s_0=0$, $s_1=1$, and
$P_*=(1,1-\lambda)$. Write $\ell_i=(a_i,b_i)^t$. Its zero and two unit conditions give
\[
 b_i=-a_i s_{i-1},\qquad a_i(s_i-s_{i-1})=1,\qquad
 a_i\big(1-(1-\lambda)s_{i-1}\big)=1 .
\]
It follows that $s_i=1+\lambda s_{i-1}$ and the closing condition is $s_n=0$. Conversely
the resulting polynomial relation makes $\lambda$ a unit, since it has constant term one;
take $s_i=1+\cdots+\lambda^{i-1}$, $a_i=\lambda^{1-i}$, $b_i=-a_i s_{i-1}$. This
constructs all entries functorially over arbitrary rings. For a width-three integral
completion, properly colour the cycle with three colours and assign $P_i$ and $\ell_i$ the
corresponding unit vector of the colour of $i$. Give $P_*$ and $L$ the vector $(1,1,1)$.
For $n=3$ the polynomial $1+\lambda+\lambda^2$ detects a primitive cube root in
characteristic zero.
\end{proof}

\begin{corollary}\label{chart:delay}
Let $p$ be an odd prime and $k\ge1$. For the cycle $n=p^k$, rank-two completions modulo
$p^r$ exist for $1\le r\le k$, with exactly $p^{r-1}$ completions at each such level, and
none exist modulo $p^{k+1}$. The special fibre of its scheme has coordinate ring $\mathbb
F_p[\epsilon]/(\epsilon^{p^k-1})$; the generic fibre is finite \'etale.
\end{corollary}
\begin{proof}
Modulo $p$, the polynomial is $(\lambda-1)^{p^k-1}$. At any integer lift $t\equiv1\pmod
p$, the sum $1+t+\cdots+t^{p^k-1}$ has valuation exactly $k$. Indeed for $t\ne1$ use
$v_p(t^{p^k}-1)=v_p(t-1)+k$, obtained by iterating the binomial theorem, and the sum at
$t=1$ equals $p^k$. This gives the count and failure to lift. The distinct nontrivial
$n$th roots in characteristic zero give the last assertion.
\end{proof}

\section{Elliptic curves with two varying entries}\label{chart:elliptic}
Apply Theorem~\ref{chart:one} to the fixed equation $y^2=x^3+Ax+B$, designating $A,B,x,y$.
On one fixed matrix pattern, two pins in one column select $A,B$. All other fixed entries
are binary. For $A,B\in\Q$ with $4A^3+27B^2\ne0$, the rational completions correspond
bijectively to $E(\Q)\setminus\{O\}$, with $x,y$ read in that column. For $y^2=x^3-t^2x$ a
single varying pin suffices. In rank zero the number of completions is
$\#E(\Q)_{\mathrm{tors}}-1$. In positive rank the ordinary projective height of the
completed matrix recovers both the rank and the regulator.

\begin{theorem}\label{chart:regulator}
Let $M(P)$ be the completion at a rational affine point on a smooth fibre, and set
$H(M)=H([1:M_{11}:\cdots:M_{uv}])$ in the absolute multiplicative Weil height. The rule
$\phi:P\mapsto [1:M(P)]$ extends to a morphism on the smooth projective curve $E$. Put
$d=\deg(\phi^*\mathcal O(1))>0$, computable from the rational functions defining the
entries. If $E(\Q)$ has rank $r>0$ and regulator $R$ for the pairing whose quadratic form
is the canonical height $\widehat h_{(O)}$, then
\[
 \#\{M\text{ rational completion}:H(M)\le B\}
 \sim \frac{\#E(\Q)_{\mathrm{tors}}\,\operatorname{vol}(B^r_1)}
               {d^{r/2}\sqrt R}\,(\log B)^{r/2}.
\]
\end{theorem}
\begin{proof}
The chart contains every affine rational point and a real arc on
each smooth fibre over $\Q$. The projective map extends across the
missing points of the smooth curve. It is nonconstant since an entry
reads $x$. Its degree $d$ is the degree of the least common pole
divisor of $1$ and the entries. By the height machine,
\[
 h(\phi(P))=d\widehat h_{(O)}(P)+O(1+\sqrt{\widehat h_{(O)}(P)}).
\]
Indeed the degree-zero difference is represented by $(Q)-(O)$.
Translation gives a fixed linear height pairing, to which
Cauchy--Schwarz applies \cite{chart:Silverman}.

The count lies between Mordell--Weil lattice counts in balls of radii
$\sqrt{(\log B)/d}+O(1)$. The lattice has covolume $\sqrt R$ and each
point has $\#E(\Q)_{\rm tors}$ lifts. Omitting $O$ costs at most one.
Finally $(x)_\infty=2(O)$ and $(y)_\infty=3(O)$ give degrees two
and three for the heights using $x$ alone and $(A,B,x,y)$, respectively.
\end{proof}

\begin{example}
The Weierstrass equation $y^2=x^3+Ax+B$ gives a single
$308\times474$ matrix with $1557$ binary pins. Numbering from zero,
the entries for $(A,B,x,y)$ have row indices $(210,240,270,300)$ in
column $61$. For example, the specialization
$(0,-7/16,1,3/4)$ satisfies the equation. The sparse pattern, its
rational factorization at this point and the construction algorithm
are given in the supplementary data.
\end{example}

\par\Needspace{8\baselineskip}
\begin{question}[One varying cube]\label{q:cube}
For a cubic $F$ over $\Q$, let its rank over $L$ be the least
length of an expression $\sum_i c_i\ell_i^3$ with $c_i$ and the
linear forms defined over $L$. Can one fix $F$ and $r$ so that
$F+t x_1^3$ has rank $r$ for every parameter over every completion
of $\Q$ and over $\overline{\Q}$, while the sets
\[
 \{n\ge0:\operatorname{rank}_{\Q}(F+2^e(2n+1)x_1^3)=r\}
\]
run through all computably enumerable sets as $e\ge0$ varies?
The slice construction in Theorem~\ref{chart:tensor} allows three
independent factors in a summand.
\end{question}


\begin{thebibliography}{99}
\raggedright
\bibitem{chart:Savi} E. Savi, \emph{A relative Nash--Tognoli theorem over $\mathbb Q$ and application to the $\mathbb Q$-algebraicity problem}, Adv. Math. \textbf{487} (2026), 110757, \href{https://doi.org/10.1016/j.aim.2025.110757}{doi:10.1016/j.aim.2025.110757}.
\bibitem{chart:Silverman} J. H. Silverman, \emph{Canonical heights on abelian varieties}, Arizona Winter School notes, 2024, \href{https://swc-math.github.io/aws/2024/2024SilvermanNotes.pdf}{lecture notes}, Sections 4--6.
\bibitem{chart:BB} M.~Bhargava and A.~Burungale,
\emph{Hilbert's tenth problem over number fields},
\href{https://arxiv.org/abs/2612.08971v2}{arXiv:2612.08971v2}
(2026), Theorem~A and \S4.4.
\bibitem{chart:Shitov} Y.~Shitov, \emph{How hard is the tensor rank?},
\href{https://arxiv.org/abs/1611.01559}{arXiv:1611.01559} (2016).
\bibitem{chart:BBmotives} P. Belkale and P. Brosnan, \emph{Matroids, motives, and a conjecture of Kontsevich}, Duke Math. J. \textbf{116} (2003), 147--188, \href{https://arxiv.org/abs/math/0012198}{arXiv:math/0012198}.
\bibitem{LV} S. H. Lee and R. Vakil, \href{https://arxiv.org/abs/1202.3934}{Mn\"ev--Sturmfels universality for schemes}, in \emph{A celebration of algebraic geometry}, Clay Math. Proc. 18 (2013), 457--468.
\end{thebibliography}
\end{document}